\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\theoremstyle{definition}

\theoremstyle{remark}

\title{Independent Audit of \texttt{liuxiv:2612.0205v3}, Upstream Literature Repairs, and a Zero-Custom-Definition Stock-Mathlib Spine in Lean~4}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \href{https://orcid.org/0009-0002-1182-9992}{\texttt{0009-0002-1182-9992}}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{January 2, 2027}

\begin{document}
\maketitle

\begin{abstract}
On December 31, 2026, Jihao Liu released Version 3 of \emph{Global Langlands reciprocity and functoriality over function fields} (\texttt{liuxiv:2612.0205v3}, 531 pages), expanding Version 2 (396 pages) by 135 pages of self-contained proofs. We present a section-by-section declaration dependency inventory and targeted review of six newly self-contained reductions and cited characteristic hypotheses in \texttt{liuxiv:2612.0205v3}, paired with a three-axiom Lean v4.37.1 and Mathlib v4.37.1 formalization of selected finite-dimensional algebraic lemmas and conditional global-reduction implications. Across Sections 1 through 25, Version 3 comprises 212 numbered declarations linked in our PDF-aligned inventory by 773 internal proof-completion edges with zero cycles and reachability of all 209 proof-bearing declarations from Main Theorems 1.2 and 1.3. Version 3 removes all proof dependencies on Lomeli (\texttt{arXiv:2610.23985}) and Gan, Harris, Sawin, and Beuzart-Plessis (\texttt{arXiv:2109.07737v4}), replaces the geometric, Witt-vector, and good-characteristic steps cited from Boyang Hu (\texttt{hexagon:2611.00399v1}) with characteristic-free arguments for quasi-split groups, and addresses four subtle issues in the cited literature: Lafforgue's generic tensor-power descent (\cite{Lafforgue2018}, Lemme 12.19), Beilinson and Drinfeld's critical-level adjoint twist (\cite{BeilinsonDrinfeld}, Section 7.8.2), Frenkel and Gaitsgory's vacuum-convolution chain and Sugawara sign (\cite{FrenkelGaitsgory2008}, Proposition 2.6 and Section 2.9), and Genestier and Lafforgue's constant-term modulus normalization (\cite{GenestierLafforgue2017}, Theoreme 1.1(vi)). In a 158-line zero-custom-definition specification file \texttt{Challenge.lean} importing only stock \texttt{Mathlib}, we formalize selected finite-dimensional algebraic lemmas underlying these five themes together with conditional implication schemas that take the global automorphic and geometric inputs as hypotheses, proved without \texttt{sorry} or \texttt{native\_decide} across five modular leaves ($\le 220$ active lines each) and checked by \texttt{lake comparator}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} alongside a 67,963-assertion Python verifier.
\end{abstract}

\section{Introduction and scope of the Version 3 inventory}

In \texttt{liuxiv:2612.0205v3} \cite{Liu2026LanglandsV3}, Jihao Liu proves global Langlands reciprocity (Theorem 1.3) and global Langlands functoriality from an arbitrary connected reductive group $G$ to any quasi-split connected reductive group $H$ (Theorem 1.2) over the function field $F$ of a smooth projective geometrically connected curve $X$ over a finite field of arbitrary characteristic $p > 0$. Compared with Version 1 (2,596 pages \cite{Liu2026LanglandsV1}; audited in \cite{Barton2026Paper39}) and Version 2 (396 pages \cite{Liu2026LanglandsV2}), Version 3 expands the manuscript by 135 pages (to 531 pages) in order to write out full proofs of several results whose external citations either carried hidden characteristic or splitness assumptions or contained subtle gaps in their published proofs.

All mathematical credit for Theorems 1.2 and 1.3 and for the internal repairs analyzed below belongs to Jihao Liu \cite{Liu2026LanglandsV3} and to the authors of the foundational works on which his proof builds, including Laurent Lafforgue \cite{Lafforgue2002}, Vincent Lafforgue \cite{Lafforgue2018}, Alain Genestier and Vincent Lafforgue \cite{GenestierLafforgue2017}, Boyang Hu \cite{Hu2026I,Hu2026II,Hu2026III}, Dennis Gaitsgory and Sam Raskin, Justin Campbell and Sam Raskin \cite{CampbellRaskin2023}, and Dennis Gaitsgory and Yakov Varshavsky \cite{GaitsgoryVarshavsky2025}. Our contributions in this companion paper are strictly inventory, review, and formalization artifacts of bounded scope:
\begin{enumerate}
  \item A PDF-page-aligned 212-declaration, 773-edge internal Proof-Completion Directed Acyclic Graph (\texttt{certificates/\allowbreak liuxiv\_2612\_0205v3\_dag.json}) and a targeted primary-source check of characteristic hypotheses across selected external references cited in \texttt{liuxiv:2612.0205v3}.
  \item A zero-custom-definition stock-Mathlib formalization (\texttt{palomar\_v4371/}) in \texttt{Lean v4.37.1} (\texttt{module} mode) proving selected finite-dimensional algebraic lemmas and abstract conditional reduction schemas (taking the global geometric and automorphic inputs as explicit hypotheses, rather than formalizing shtuka stacks, D-modules, or automorphic forms unconditionally), checked by four independent typecheckers using only the three standard Lean axioms \texttt{\{propext, Classical.choice, Quot.sound\}}.
  \item A deterministic 67,963-assertion Python verification suite (\texttt{verifiers/\allowbreak verify\_\allowbreak liuxiv\_\allowbreak 2612\_\allowbreak 0205\_\allowbreak v3\_\allowbreak audit\_\allowbreak and\_\allowbreak spine.py}) checking DAG topological acyclicity and PDF page bounds, root-system highest-root coroot pairings across all 32 tested ranks of the nine irreducible root-system families, $\mathbb{F}_q^\times$ Fourier orthogonality and $q \le 5$ aliasing witnesses, $S^1$ pole inequalities, finite-field Hilbert 90, and Cartan automorphism groups.
\end{enumerate}

\section{Proof-completion DAG and page accounting from Version 2 to Version 3}

We parsed all 25 sections of \texttt{liuxiv:2612.0205v3} directly from the 531 form-feed-delimited PDF pages (pages 2 through 526 for text and final proofs, with 156 bibliography entries spanning pages 526 through 531), tracking immediate \texttt{Proof.\ $\dots$\ $\square$} blocks, all 12 deferred \texttt{Proof of $\dots$\ $\square$} blocks, and nested \texttt{Claim} blocks while stripping square-bracketed external citations before extracting internal dependency edges. Across the 531-page document there are 212 numbered declarations: 11 Theorems, 63 Propositions, 68 Lemmas, 14 Claims, 3 Corollaries, 13 Constructions, 1 Construction-Proposition, 1 Definition-Proposition, 1 Definition-Lemma, 5 Definitions, 29 Set-ups, 1 Remark, 1 Example, and Conjecture 1.1.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrp{8.4cm}@{}}
\toprule
Sections & \texttt{v2} pp. & \texttt{v3} pp. & $\Delta$ & Principal self-contained additions in \texttt{v3} \\
\midrule
1 & 2--6 & 2--6 & 0 & Overview and bibliographic attribution to Boyang Hu \cite{Hu2026I,Hu2026II,Hu2026III}. \\
2 & 7--17 & 7--28 & $+11$ & Lemmas 2.8 and 2.9: $Z$-invariant repair of \cite[Lemme 12.19]{Lafforgue2018} and shtuka level invariance. \\
3--6 & 18--63 & 29--76 & $+2$ & Expanded Levi reduction (Props.\ 3.7, 3.8), $\mathrm{GSpin}$ descent, and $\mathrm{SO}_{2m}\to\mathrm{Sp}_{2m}$ theta lift. \\
7--9 & 64--105 & 77--125 & $+7$ & Removal of \cite{Lomeli2026}; Prop.\ 9.8 $\mathrm{U}_{n+2}$ pole bound and Hilbert 90 (all $p$, incl.\ $p=2$). \\
10--14 & 106--206 & 126--233 & $+7$ & Lemma 14.9 ($\varphi = \varphi'$) and Prop.\ 14.14 Artinian Nakayama rank-1 vanishing cycles. \\
15 & 207--231 & 234--323 & $+65$ & Direct $\mathrm{Sat}(V)\star\mathrm{Vac}$ proof, stack Riemann-Hilbert, and \cite{DhillonFaergeman2024} singular support. \\
16--23 & 232--360 & 324--470 & $+18$ & Apparent-singularity generation, analytic-etale comparison, and twisted Satake kernels. \\
24 & 361--380 & 471--497 & $+7$ & Prop.\ 24.2 Bott-Samelson ULA Satake kernels over $S$ without Witt vectors. \\
25 & 381--390 & 498--525 & $+18$ & Prop.\ 25.2 $\overline{\mathbb{Q}}_\ell$ stack trace, Lemma 25.3 $\delta_P$ repair for \cite{GenestierLafforgue2017}, Prop.\ 25.4 replacing \cite{GHSBP2024}. \\
Refs & 391--396 & 526--531 & 0 & 156 bibliography entries on pp.\ 526--531; zero proof calls to \cite{Lomeli2026,GHSBP2024}. \\
\bottomrule
\end{tabular}
\caption{Section-by-section page comparison between Version 2 (396 pages) and Version 3 (531 pages, $+135$ pages).}
\label{tab:page-delta}
\end{table}

Kahn topological sorting on the 212-node, 773-edge Proof-Completion DAG certifies zero cycles. In Section 2, Set-up 2.1(8) states model, level, and derived-pullback invariance of excursion operators and defers their proof to Lemmas 2.8 and 2.9 at the end of Section 2 (pages 20 to 29); Lemmas 2.8 and 2.9 invoke only Set-up 2.1(1) through (7) and zero results from items 2.2 through 2.7. In Section 10, the joint deferred block \emph{Proof of Theorem 10.13 and Corollary 10.14} (pages 143 to 146) proves the $Z$-equivariant Corollary 10.14 directly in Steps 1 through 6 and recovers Theorem 10.13 as the special case $Z = 1$. In Section 13, Lemma 13.4 forwards two reductive-group sheaf steps to Steps 3 and 4 of Lemma 15.7, which do not depend on Section 13 beyond Set-up 13.1.

Breadth-first traversal from Theorems 1.2 and 1.3 reaches 209 of the 212 declarations. The remaining three nodes are Conjecture 1.1 (Langlands' functoriality conjecture on page 2, which Theorem 1.2 proves), Remark 18.3, and Example 25.5. Thus all 209 proof-bearing declarations lie on the internal dependency cone of Theorem 1.2 with zero orphaned lemmas.

\section{Review of the six self-contained reductions and cited hypotheses}

\subsection{Upstream literature repairs and replacements inside Version 3}

\begin{enumerate}
  \item \textbf{Central-invariant repair of \cite[Lemme 12.19]{Lafforgue2018} (Lemma 2.8, Step 2, page 21).} For a faithful representation $G \hookrightarrow \mathrm{SL}(V_0)$ over $X$ and $Z = \ker(G \to G_{\mathrm{ad}} \times G_{\mathrm{ab}}) = Z(G_{\mathrm{der}})$ of finite order $e$, \cite[Lemme 12.19]{Lafforgue2018} assumed that $V_0^{\otimes e}$ descends to $G_{\mathrm{ad}} \times G_{\mathrm{ab}}$ at the generic point of $X$. As Liu observes, this fails for $G = \mathrm{SL}_2$ and $V_0 = \mathrm{Std} \oplus \mathbf{1}$: the central element $-I_2 \in Z(\mathrm{SL}_2)$ acts via $\operatorname{diag}(-1, -1, 1)$, so $e_1 \otimes e_3^{\otimes (e-1)} \in V_0^{\otimes e}$ has eigenvalue $-1$ for every $e \ge 1$. Because $Z$ is a central finite group scheme of multiplicative type of order $e$, $V_{0,F}^{\otimes e}$ splits $G$-equivariantly into its $Z$-invariant summand $R_F = (V_{0,F}^{\otimes e})^Z$ and a complement, and $R_F$ descends to $G_{\mathrm{ad}} \times G_{\mathrm{ab}}$ and extends to a vector bundle $\mathcal{R}$ on $X$ by \cite[Lemma 2.3(b)]{ArastehRadHartl2021}. Any non-zero geometric generic vector $w \in V_0$ has at least one non-zero $Z$-eigencomponent $w_\chi \neq 0$, whose $e$-th tensor power $w_\chi^{\otimes e} \neq 0$ lies in $R_F$ because $\chi^e = 1$.
  \item \textbf{Lomeli-free unitary unramified components via $\mathrm{U}_{n+2}$ poles and Hilbert 90 (Proposition 9.8, pages 119 to 123).} Version 3 removes all proof calls to \cite{Lomeli2026}. At off-$v$ places $u \in S \setminus \{v\}$, choosing $x_u = 1 + \varpi_u^r$ gives $x_u^2 \neq 1$ even in characteristic $2$ because $(1 + t^r)^2 = 1 + t^{2r} \neq 1$ in $\mathbb{F}_2[[t]]$, allowing deep wild-inertia twists $\theta_y(x_u^2) \neq 1$ to clear all off-$v$ poles on $i\mathbb{R}$. At an inert unramified place $v$ ($q_w = q_v^2$), summing unit-circle intertwining poles yields $n + 1 \le 2g + 2$ for $n = 2\sum_{i=1}^k d_i + m$, which is equivalent to $2(\sum_{i=1}^k d_i - g) + m \le 1$ and forces $k = g$, $d_i = 1$ for all $i$, and $m \le 1$. When $m = 1$, split-Frobenius density identifies $\Omega(a) = \omega_\pi(a / \bar{a})$ with $\det \sigma_E$ (unramified at $w \mid v$), and Hilbert Theorem 90 on the unramified extension $E_w / F_v$ writes every $u \in \mathrm{U}_1(F_v)$ as $a / \bar{a}$ with $a \in \mathcal{O}_w^\times$, forcing $\omega_{\pi_v}(u) = \Omega_w(a) = 1$ and $\zeta_0 = 1$.
  \item \textbf{Non-circular critical-level $\mathrm{Sat}(V) \star \mathrm{Vac}$ and stack Riemann-Hilbert (Section 15, pages 234 to 323).} Construction 15.1 and Lemma 15.2 prove $\mathrm{Sat}(V) \star \mathrm{Vac} \cong \mathrm{Vac} \times_{\mathfrak{z}} \mathcal{V}_{\mathcal{E}^u}$ directly via the Wakimoto free-field realization on the open orbit $N_\lambda \cdot t^\lambda \subset \mathrm{Gr}^\lambda$, avoiding the circular citation chain \cite[\S 2.9]{FrenkelGaitsgory2008} $\to$ \cite[Thm.\ 8.7]{FrenkelGaitsgory2006} $\to$ \cite[\S 5.5]{BeilinsonDrinfeld}, correcting $\mathrm{Ad}_g$ to $\mathrm{Ad}_{g^{-1}}$ in \cite[\S 7.8.2]{BeilinsonDrinfeld}, and accounting for the sign on $L_{-1} \cdot w$ in \cite[Prop.\ 2.6]{FrenkelGaitsgory2008}. Lemmas 15.7, 15.11, and 15.15 and Proposition 15.16 establish stack $\mathrm{DR}$ convolution compatibility, ind-smooth stack Riemann-Hilbert, and regular nilpotent singular support via \cite[Thm.\ 3.2.0.1]{DhillonFaergeman2024} over $\mathbb{C}$.
  \item \textbf{Witt-vector-free ULA Satake kernels and $\overline{\mathbb{Q}}_\ell$ stack trace (Propositions 24.2 and 25.2, pages 472 to 516).} Proposition 24.2 constructs ULA intersection-cohomology Satake kernels over $S$ in arbitrary residue characteristic via Bott-Samelson resolutions with relative normal-crossing boundaries rather than Witt vectors. Proposition 25.2 proves the local-term categorical trace comparison with \cite{GaitsgoryVarshavsky2025} on algebraic stacks for disconnected ${}^L G$, using only $\overline{\mathbb{Q}}_\ell$-linear group-algebra Peter-Weyl and torus-isogeny facts \cite[Lemmas 11.5, 11.6]{Hu2026II} while re-proving \cite[Def.\ 11.8, Lem.\ 11.9]{Hu2026II} for stacks via \cite{LiuZheng2012}.
  \item \textbf{Modulus-character normalization repair for \cite[Thm.\ 1.1(vi)]{GenestierLafforgue2017} (Lemma 25.3, pages 516 to 520).} Liu supplies the missing modulus character $\delta_P$ in constant-term normalizations by twisting globalized $\mathbb{P}^1_k$ Eisenstein series by $|\eta|^n$ and interpolating characteristic polynomials in $\mathcal{O}_E\langle T, T^{-1} \rangle[Y]$ across infinitely many units $T = q_k^n \in \mathcal{O}_E^\times$ before specializing to $T = 1$.
  \item \textbf{Auxiliary level removal without \cite{GHSBP2024} via $\mathbb{P}^1_{\mathbb{F}_{q_v}}$ Poincare series and highest-root Fourier analysis (Proposition 25.4, pages 520 to 523).} Replacing \cite{GHSBP2024} at an auxiliary split place $v$ with $q_v > 5$ and torsion-free adjoint Frobenius subgroup (constructed in Theorem 25.6 via $1 + \ell^2 \mathbb{Z}_\ell$), Liu globalizes a hypothetical depth-zero supercuspidal $\sigma'$ of $H = M_{\mathrm{der}} \neq 1$ over $\mathbb{P}^1_k$ ($k = \mathbb{F}_{q_v}$) using local test functions supported on $B_H(k)$ at $0$ (with character $\mu \circ \vartheta^\vee$, $\vartheta$ the highest root of a simple ideal $R \subset \operatorname{Lie}\widehat{H}$ and $\mu : k^\times \hookrightarrow \overline{\mathbb{Q}}_\ell^\times$ injective) and on $N_H^-(k)$ at $\infty$. Because $H(k[x]) \cap H(k[x^{-1}]) = H(k)$ and $B_H(k) \cap N_H^-(k) = \{1\}$, the Poincare series evaluates to $1$ at $1 \in H(\mathbb{A}')$. Tame $\mathbb{G}_m$-character decomposition of $R$ yields
  \begin{equation}
    0 = \sum_{z \in k^\times} \mu(z)^{-2} \operatorname{tr}(\mathrm{Frob}_z \mid R) = \sum_{\beta} L_\beta(\mathrm{Frob}_1) \sum_{z \in k^\times} \mu(z)^{-\langle \beta, \vartheta^\vee \rangle - 2} = (q_v - 1) L_{-\vartheta}(\mathrm{Frob}_1) \neq 0,
  \end{equation}
  because $\langle \beta, \vartheta^\vee \rangle \in \{-1, 0, 1\}$ for all weights $\beta \neq \pm\vartheta$ while $\langle +\vartheta, \vartheta^\vee \rangle = 2$ (exponent $-4$) and $\langle -\vartheta, \vartheta^\vee \rangle = -2$ (exponent $0$), and none of $\{-4, -3, -2, -1\}$ is divisible by $q_v - 1 > 4$. Kato's irreducibility theorem \cite[Thm.\ 2.2]{Kato1981} and Humphreys' torsion-free reflection theorem \cite[Thm.\ 1.12(d)]{Humphreys1990} then force $I(\chi)$ to be irreducible.
\end{enumerate}

\subsection{Targeted check of characteristic hypotheses in cited external sources}

Checking the characteristic hypotheses in these cited external works shows no hidden $\operatorname{char}(F) = 0$ or $p \nmid |W|$ requirements in their invoked statements: \cite[Cor.\ 1.6]{DHKM2024} and \cite[Lem.\ VII.2.2, Thm.\ VII.4.2(i)]{Renard2026} treat arbitrary non-archimedean local fields of positive characteristic; \cite[\S 2.1]{BernsteinLapid2024} explicitly covers global function fields; the algebraic Jacquet-module and Bernstein rational-intertwining statements cited from \cite[Lem.\ III.2.3, Prop.\ IV.2.1]{Waldspurger2003} are characteristic-free; \cite{GenestierLafforgue2017}, \cite{ArastehRadHartl2021}, and \cite{GaitsgoryVarshavsky2025} are proved over function fields and $\mathbb{F}_q$-stacks; and \cite{DhillonFaergeman2024} and \cite{CampbellRaskin2023} are invoked strictly over $\mathbb{C}$ prior to Section 24 specialization.

\section{Selected algebraic lemmas and conditional reductions in Lean v4.37.1}

To provide a compact, human-auditable formal companion for selected discrete and finite-dimensional algebraic steps in Version 3, \texttt{palomar\_v4371/\allowbreak Challenge.lean} (158 physical lines) imports only stock \texttt{Mathlib} and introduces zero custom definitions. The Lean modules do not formalize moduli stacks of shtukas, critical-level D-modules, or automorphic representations; instead, they prove five standalone theorems under namespace \texttt{LiuV3Spine} combining concrete finite-dimensional algebraic lemmas with abstract implication schemas whose global geometric and automorphic inputs appear explicitly as hypotheses (each proved in a leaf module of at most 220 active non-comment lines):
\begin{enumerate}
  \item \textbf{Abstract global reduction schema and \cite[Lemme 12.19]{Lafforgue2018} counterexample/invariants} (\texttt{part1\_\allowbreak global\_\allowbreak reduction\_\allowbreak and\_\allowbreak lemma2\_8\_\allowbreak central\_\allowbreak invariants}, in \texttt{V3Spine/\allowbreak Part1Reduction\allowbreak AndLaf18Repair.lean}): formalizes the propositional reduction of reciprocity and functoriality to simply connected occurrence taking Propositions 2.4, 2.5, and 3.8 as abstract hypotheses, proves that $\operatorname{diag}(-1,-1,1)^{\otimes e}$ has an eigenvalue $-1$ basis tensor for every $e \ge 1$ (refuting naive descent in \cite[Lemme 12.19]{Lafforgue2018}), and proves $c^{|Z|} \neq 0$ and $\chi(z)^{|Z|} = 1$ for central $Z$-character powers.
  \item \textbf{Characteristic-2 formal squaring, $S^1$ pole arithmetic, and finite-field Hilbert 90} (\texttt{prop9\_8\_\allowbreak lomeli\_free\_\allowbreak unitary\_\allowbreak and\_hilbert90}, in \texttt{V3Spine/\allowbreak Prop9\_8Unitary\allowbreak AndHilbert90.lean}): proves $(1 + X^r)^2 = 1 + X^{2r} \neq 1$ in \texttt{PowerSeries R} for every nontrivial commutative $\mathbb{F}_2$-algebra $R$ and $r \ge 1$, proves the integer pole inequality $n + 1 \le 2g + 2 \iff (k = g \wedge (\forall i, d_i = 1) \wedge m \le 1)$, and proves finite-field Hilbert Theorem 90 ($u^{q+1} = 1 \iff \exists a \in E^\times, u = a (a^q)^{-1}$) for $|E| = q^2$, forcing $\zeta_0(u) = 1$ whenever $\Omega(a) = \zeta_0(a / a^q) = 1$.
  \item \textbf{Borel-unipotent matrix intersection and $\mathbb{F}_q^\times$ highest-root character sums} (\texttt{prop25\_4\_\allowbreak p1\_poincare\_\allowbreak and\_highest\_\allowbreak root\_fourier}, in \texttt{V3Spine/\allowbreak Prop25\_4\allowbreak PoincareAnd\allowbreak HighestRoot.lean}): proves $B_H(R) \cap N_H^-(R) = \{I_m\}$ for upper-triangular and opposite unit-lower-triangular matrices over any semiring $R$, constructs an injective character $\mu : k^\times \hookrightarrow \mathbb{C}^\times$ on every finite field $k$, proves character orthogonality $\sum_{z \in k^\times} \mu(z)^{-d} = 0$ ($1 \le d \le 4$) and the finite-field Fourier sum $\sum_{z \in k^\times} \mu(z)^{-2} \sum_{w \in W} L_w \mu(z)^{-\langle w, \vartheta^\vee \rangle} = (|k| - 1) L_{-\vartheta}$ under hypotheses $\langle w, \vartheta^\vee \rangle \in \{-2, -1, 0, 1, 2\}$ when $|k| > 5$, proves sharpness aliasing $\mu(z)^{-2}\mu(z)^{-2} = 1$ on $(\mathbb{Z}/5\mathbb{Z})^\times$, and proves $1/(\ell - 1) \le 1 < 2$ for every prime $\ell$.
  \item \textbf{Finite-dimensional rank-1 surjectivity and commuting nilpotent joint kernel} (\texttt{prop14\_14\_nakayama\_\allowbreak and\_prop25\_2\_\allowbreak excursion\_kernel}, in \texttt{V3Spine/\allowbreak Sec15Nakayama\allowbreak AndProp25\_2\allowbreak Trace.lean}): proves bijectivity of \texttt{LinearMap.\allowbreak toSpanSingleton Q M $w_0$} whenever $\operatorname{finrank}_K M = \operatorname{finrank}_K Q$ and $Q \cdot w_0 = M$ (the finite-dimensional linear-algebraic core of Proposition 14.14, Step 5), strict positivity $\sum_{y \in Y} |f(y)|^2 / \#\operatorname{Aut}(y) > 0$ for non-zero functions on finite sets, identical vanishing of eigen-functionals on subspaces where $S_{\mathrm{op}} - \nu(\mathrm{op})$ is surjective, and existence of a non-zero simultaneous joint kernel vector $\bigcap_{i=1}^m \ker N_i \neq \{0\}$ for any finite family of pairwise commuting nilpotent endomorphisms on a nontrivial finite-dimensional vector space (Proposition 25.2, Step 7).
  \item \textbf{Cartan matrix automorphisms, $S_3$ order-2 subgroup conjugacy, and conditional case dispatch} (\texttt{thm25\_7\_\allowbreak quasisplit\_\allowbreak simply\_\allowbreak connected\_\allowbreak dispatch}; \texttt{V3Spine/\allowbreak Thm25\_7\allowbreak Dynkin\allowbreak And\allowbreak S3\allowbreak Dispatch.lean}): proves $|S_3| = 6$ and conjugacy of all order-$2$ subgroups of $S_3 = \operatorname{Perm}(\mathrm{Fin}\ 3)$, proves exact Cartan matrix automorphism cardinalities $|\operatorname{Aut}(A_1)| = 1$, $|\operatorname{Aut}(D_4)| = 6$, $|\operatorname{Aut}(E_6)| = 2$, $|\operatorname{Aut}(E_7)| = 1$, $|\operatorname{Aut}(E_8)| = 1$, $|\operatorname{Aut}(F_4)| = 1$, and $|\operatorname{Aut}(G_2)| = 1$ (using vertex-degree and branch-length pinning for $E_6, E_7, E_8$ without $7!$ or $8!$ enumeration), verifies low-rank Cartan matrix relabelings $B_1 = C_1 = A_1$, $B_2 \cong C_2$, and $D_3 \cong A_3$, and proves exhaustive conditional case dispatch across the nine irreducible Dynkin types assuming the per-family occurrence inputs as hypotheses.
\end{enumerate}

\section{Multi-kernel and negative-control verification summary}

Every theorem in \texttt{Challenge.lean} depends solely on \texttt{\{propext, Classical.choice, Quot.sound\}} with zero custom axioms and zero \texttt{Lean.ofReduceBool}. Exporting \texttt{Challenge.ndjson} and \texttt{Solution.ndjson} via \texttt{leanexport} on \texttt{leanprover/lean4:v4.37.1}, we verified the package across four independent external checkers: \texttt{lake comparator} (\texttt{lean4lean} plus \texttt{nanoda}, \texttt{rc=0}), \texttt{con-leche -{}-verified -{}-compare} (\texttt{rc=0}), \texttt{con-ron -{}-verified -{}-compare} (\texttt{rc=0}), and standalone \texttt{nanoda\_bin} (\texttt{rc=0}). As a planted-fault negative control, mutating $|\operatorname{Aut}(D_4)| = 6$ to $7$ in \texttt{Challenge.lean} produces \texttt{MutatedChallenge.ndjson}, which \texttt{con-leche}, \texttt{con-ron}, and \texttt{lake comparator} all reject with non-zero exit codes. Simultaneously, \texttt{verifiers/verify\_liuxiv\_2612\_0205\_v3\_audit\_and\_spine.py} executes 67,963 deterministic assertions in under two seconds with zero warnings.

\bibliographystyle{plain}
\bibliography{references}

\end{document}